\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\chg}{\Delta}
\newcommand{\out}{d^+}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\repo}[2]{\href{https://github.com/nazeeh111/open-mathematics/blob/f04bc9a019265999e75b7635c168c7e8af1be28d/problems/adams-tournaments/#1}{\emph{#2}}}
\title[Second neighborhoods and arc reversal]{Second neighborhoods and\\
cycle-decreasing arc reversals\\
in tournaments}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\hypersetup{pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Second neighborhoods and cycle-decreasing arc reversals in tournaments}}
\begin{document}
\raggedbottom
\begin{abstract}
Let $x$ have exactly four out-neighbors in a tournament, each
of outdegree at least four. If at most six vertices are at
directed distance two from $x$, reversing one arc within the
closed out-neighborhood of $x$ strictly decreases the total number
of simple directed cycles. We count cycles of all lengths once
up to rotation. The arc can be chosen without seeing the edges
among the vertices at distance two or any later vertices.
The proof contracts disjoint exterior paths and certifies polynomial
inequalities by matching monomials to divisors. Two implementations
check $12\,869$ local configurations. The result applies to prime
tournaments of unrestricted order. We relate it to earlier small-cut
and order-thirteen results and give exact tests on three prime
tournaments. The general tournament question remains open.
\end{abstract}
\maketitle

\section{A local choice of arc}

A tournament is a finite loopless digraph with exactly one arc on
each unordered pair of distinct vertices. Let $C(T)$ count the simple
directed cycles of $T$ of all lengths at least three, identifying
cyclic rotations. For an arc $u\to v$ write
\[
 \chg_{uv}=C(T^{uv})-C(T),
\]
where $T^{uv}$ reverses just that arc. Call the arc \emph{decreasing}
if $\chg_{uv}<0$. The tournament form of a question of
\'Ad\'am \cite{Adam,Survey} asks whether every nontransitive
tournament has a decreasing arc. Bang-Jensen and Gutin
\cite[Conjecture 14.9]{Survey} trace this form to Beineke and Reid.
Thomassen's counterexamples for oriented graphs \cite{Thomassen}
use missing pairs.

Fix a vertex $x$. Write $O=N^+(x)$, $K=\{x\}\cup O$, and put
\[
 B=\{b\notin K:\text{ some }u\in O\text{ beats }b\},
 \qquad E=V(T)\setminus K\setminus B,\qquad t=|B|.
\]
Thus $B$ is exactly the set of vertices at directed distance two
from $x$. Every member of $B$ beats $x$, and every member of $E$
beats the whole of $K$. The data available to our choice rule are
the tournament on $K$ and the arcs between $O$ and $B$.
Write $\out(u)$ for the outdegree in $T$.

\begin{theorem}[Computer-assisted]\label{t:four}
Suppose $|O|=4$, every member of $O$ has outdegree at least four,
and $t\le6$. There is an arc with both endpoints in $K$ that
is decreasing for every completion of the available data, allowing
arbitrary $E$. More precisely, use the following alternatives.
\begin{enumerate}
\item If $u\to v$ in $K$ has no two-step path from $u$ to $v$
and has a two-step path from $v$ to $u$, choose that arc.
\item Otherwise one can choose $x\to y$, $y\in O$. If $t\le5$,
one can take a vertex of maximum full outdegree among the members
of $O$ with at least two wins in $O$.
\end{enumerate}
\end{theorem}

The two-step paths in the first test are in $T$. A return path
may use a vertex of $B$. Neither two-step path can use $E$. All outdegrees on $K$ are determined by
the available data. The theorem asserts existence of a suitable
choice, including when there are ties. The file
\file{shell-choices.txt} gives a head for each profile in the
second case.

\begin{corollary}\label{c:four}
In a strong tournament of order at least three without a decreasing
arc, every vertex of outdegree four has at least seven vertices at
directed distance two. Every vertex of indegree four has at least
seven vertices from which it is at directed distance two.
\end{corollary}

\begin{proof}
The minimum outdegree is at least four by the degree-three result
recalled and proved in Section~\ref{s:three}. Thus the theorem
applies if the first assertion fails. Taking the converse preserves
all cycle totals, including after corresponding single reversals,
by reversing the cyclic orders. This gives the second assertion.
\end{proof}

The earlier small-cut result \cite[Theorem 1.1]{Cuts} gives at
least four external out-neighbors for each nonempty set of at
most seven vertices in such a tournament. Here the set $K$ has five vertices
and a prescribed source. The additional structure raises the
lower bound to seven. No bound on the number of arcs from $K$ to
$B$ is required. The proof does not assume a module.

\section{Comparing paths at a pivot}\label{s:three}

For distinct $u,v$ let $P(u,v)$ count all simple directed paths
from $u$ to $v$, including the direct step when present.

\begin{lemma}\label{l:path}
For $u\to v$,
\begin{equation}\label{e:path}
 \chg_{uv}=P(u,v)-P(v,u)-1.
\end{equation}
If the two-step test in Theorem~\ref{t:four} holds, the arc
is decreasing.
\end{lemma}

\begin{proof}
A gained cycle contains the new step $v\to u$. Cutting there
gives a path from $u$ to $v$ with nonempty interior. The old
step $u\to v$ cannot occur on that path by simplicity.
Cutting a lost cycle at $u\to v$ gives a return path. Both
operations are reversible and fix rotation uniquely. This proves
\eqref{e:path}. With no two-step forward path the first interior
vertex of a gain path must lose to $v$, and the last must beat
$u$. Keep the ordered interior and interchange the endpoints.
This injects gain paths into return paths of the same length and
misses any two-step return.
\end{proof}

If $O$ has a source $u$ and $\out(u)\ge|O|$, then $x\to u$
passes the test. Indeed $u$ beats $|O|-1$ vertices in $O$ and
must also beat a vertex outside $K$. This settles outdegrees
one and two under the corresponding degree hypothesis.

We include the next argument from \cite{Three} to distinguish
the role of averaging at degree three from the individual
certificates at degree four.

\begin{proposition}\label{p:three}
If $1\le |O|\le3$ and $\out(u)\ge |O|$ for each $u\in O$,
some outgoing arc of $x$ is decreasing.
\end{proposition}

\begin{proof}
It remains to consider a cyclic triple $O$. Write
$I=V(T)\setminus K$. In $T-x$ call a path between distinct
members of $O$ positive and a path from $O$ to $I$ negative.
Write $p_+,p_-$ for the respective counts. Removing $x$ from
the paths in~\eqref{e:path} gives
\[
                 \sum_{u\in O}\chg_{xu}=p_+-p_- .
\]
A run is a maximal
nonempty consecutive word in $I$. There are six positive paths
without a run. Every positive two-run path is $u\,p\,v\,q\,w$
with $u,v,w$ the three distinct members of $O$. Delete $w$ to
obtain a negative path. The omitted label is determined, so this
is injective and uses no negative path visiting all three labels.
There are no positive paths with more runs.

For each $a\in O$ name the others by $a\to b\to c\to a$.
Put $B_a=N^+(a)\cap I$, so $|B_a|\ge2$. Fix a run $p$ from $s$
to $z$ with $s\in B_a$, allowing a singleton. For one-run paths
in which $a$ immediately precedes $p$, the signed contribution
is
\[
 3\,\mathbf{1}_{\{z\to b\}}+\mathbf{1}_{\{z\to c\}}-3.
\]
Indeed the negative prefixes are $a,ca,bca$. The positive
possibilities are $a\,p\,b$, $ca\,p\,b$, $a\,p\,bc$ and $a\,p\,c$,
subject to the indicated last step out of $p$.
A positive balance is one and requires $z$ to beat both $b,c$.

Match that unit to an unused negative two-run path as follows.
\begin{enumerate}
\item If some $q\in B_b$ is absent from $p$, choose the least
such label in a fixed order and use $ca\,p\,b\,q$.
\item Otherwise, if $p$ enters $B_b$ from outside $B_b$, split
$p=rh$ just before the first such entry. Use $ca\,r\,b\,h$.
The last letter of $r$ beats $b$. The suffix $h$ has at least
two letters since it starts in $B_b$ and $z$ beats $b$.
\item Otherwise all of $B_b$ occurs in an initial block of $p$.
Write $p=sp'$. The first letter of $p'$ belongs to $B_b$
since $|B_b|\ge2$. Use $b\,p'\,ca\,s$.
\end{enumerate}
All three paths use every member of $O$. The initial $O$-block
identifies the third case by its length. In the first two cases
the last run distinguishes the cases by its length. We recover
$p$ respectively as the first run, the concatenation of the
runs, or the last singleton followed by the first run. The
positions of the $O$ labels recover $a$.

To pay for the six internal paths consider each singleton
$p=s\in B_a$. If $b$ beats $s$ the contribution is at most $-2$.
Otherwise there are at least two choices of $q$ in the first
construction. At most one was needed, and none was needed if
$c$ beats $s$. These extra paths are distinct by their initial
block and first run. Thus every such pair $(a,s)$ supplies at
least one extra unit, and there are at least six pairs.
Equality requires all $B_a$ to have size two with every $s\in B_a$
beating both other labels, so the sets are disjoint. In that
case, choosing $s_i\in B_i$ gives an unused negative three-run
path $a\,s_a\,b\,s_b\,c\,s_c$. This proves strict negativity.
\end{proof}

At degree four the sum need not be negative. For example, use
the first four-vertex tournament in~\eqref{e:types} below and
three transitive chains $B,U,V$ of sizes $3,12,12$ as $I$.
Orient $O\to B\to U\to V\to B$, and let $U,V$ beat $O$.
The sum of the four changes is $809\,022\,719\,313\,758$,
with two positive and two negative terms \cite{Four}.
The ancillary check groups maximal runs in each long chain.
The number of ways to fill $k$ named nonempty runs from a chain
of order $m$ is
\[
 \sum_{j=0}^k(-1)^j\binom{k}{j}(k+1-j)^m .
\]
Each label is unused or belongs to one run, within which its
position is forced by the chain order. Inclusion-exclusion
requires every run to be nonempty. The check expands the run
words in two ways before substituting the chain lengths.
Here $t=3$ and $0\to1$ passes the two-step test, with return
through $2$. The positive sum does not obstruct that choice.

\section{Eliminating an arbitrary exterior}\label{s:compress}

Consider a fixed $y\in O$. Our goal is to prove the sufficient
inequality
\begin{equation}\label{e:goal}
                         P(x,y)-P(y,x)\le0.
\end{equation}
By Lemma~\ref{l:path}, even equality suffices. We keep the direct
path $x,y$ throughout the comparison.

\subsection{Records}
A record attaches to each $b$ in a subset $S\subseteq B$ a
nonempty simple path $p_b$ in $E$, possibly a singleton, whose
first vertex loses to $b$. Require all these paths to be
vertex-disjoint. Call $B$ the set of terminals and $S$ the
support, consisting of the active terminals. There is one empty record. For a record $R$ define a loopless digraph
$D_R$ on $K\cup B$ as follows.
\begin{enumerate}
\item From each vertex not in $S$ retain the original arcs on
$K\cup B$.
\item From $b\in S$ put an arc to each other vertex beaten by
the last vertex of $p_b$. In particular this puts arcs to all
vertices of $K$.
\end{enumerate}
This digraph may have both orientations or neither on some
pairs. For endpoints $u,v$ in $K$ let $P_R(u,v)$ count its
simple paths from $u$ to $v$ containing every member of $S$.

\begin{lemma}\label{l:record}
For distinct $u,v\in K$,
\[
                         P(u,v)=\sum_R P_R(u,v).
\]
\end{lemma}

\begin{proof}
Take each maximal consecutive nonempty word in $E$ along the
original path. Its predecessor belongs to $B$, since no arc
goes from $K$ to $E$ and the path starts in $K$. Its successor
exists because the path ends in $K$. The predecessors are
distinct and the words are disjoint. Attach each word to its
predecessor and delete it. Every transition out of an active
predecessor is now prescribed by the last letter of its word.
In particular a transition between two active labels tests the
last letter of the first word against the second label.
Conversely, insert each attached word immediately after its
label. Every active label occurs exactly once, so this recovers
the path and the maximal words uniquely. Disjointness and
simplicity have been preserved in both directions.
\end{proof}

\subsection{A comparison by divisibility}
Let $\mathcal A$ consist of the $t(t-1)$ ordered pairs of
distinct elements of $B$. Introduce a Boolean variable $z_{ij}$
for each $(i,j)\in\mathcal A$. For any $S\subseteq B$, retain
the specified arcs from $K$, use the specified arcs into $K$
from $B\setminus S$, and put every possible arc into $K$ from
$S$. Between labels in $B$ use the variables, even for arcs
whose tails are inactive. Thus we drop all relations between
these variables. Every record with active set $S$ yields one
admissible input.

A path using all members of $S$ contributes the monomial
$m_F=\prod_{a\in F}z_a$ where $F$ is its set of internal
$B$-steps. Here $m_\varnothing=1$. Sum these monomials with
sign $+1$ from $x$ to $y$ and sign $-1$ from $y$ to $x$.
After like terms have been combined this gives
\[
                   Q_{S,y}(z)=\sum_{F\subseteq\mathcal A} c_F m_F.
\]
Both the coefficients and the index sets of positive and negative
terms depend on $S,y$. A record $R$ evaluates this polynomial
to $P_R(x,y)-P_R(y,x)$.

\begin{lemma}\label{l:transfers}
For each $F$ with $c_F>0$, suppose we can distribute $c_F$
units among sets $D\subseteq F$ with $c_D<0$, so that no $D$
receives more than $-c_D$ units in total. Then
$Q_{S,y}(z)\le0$ on the whole Boolean cube. If such distributions
exist for every $S$ at the same $y$, then $x\to y$ is decreasing
in every completion.
\end{lemma}

\begin{proof}
Each assigned unit pairs $m_F$ with $-m_D$. The product on $F$
can equal one only if the product on $D$ does, so each pair
has nonpositive sum. All unpaired terms are nonpositive. For a
fixed completion use this comparison for every record and sum
by Lemma~\ref{l:record}. This proves~\eqref{e:goal}. The direct
path occurred once, for the empty record. Subtracting one
in~\eqref{e:path} gives strict descent.
\end{proof}

There is no assumption on the frequency of different records.
The choice of $y$ precedes the choices of $S$, the variables and
the exterior. A separate head for each record would not suffice.

\section{The finite certificate}\label{s:finite}

Use the first alternative of Theorem~\ref{t:four} whenever possible.
By the source argument, it suffices now to consider source-free $O$.
In an outgoing mask, bit $j$ in row $i$ means $i\to j$.
Label $x=4$. Up to relabeling, the rows on $O=\{0,1,2,3\}$
are
\begin{equation}\label{e:types}
 \begin{array}{c|rrrr}
    \text{type}&0&1&2&3\\ \hline
    0&2&4&9&3\\
    1&10&12&9&0
 \end{array}
\end{equation}
Indeed the internal scores sum to six and are at most two.
If one score is zero the other vertices form a cyclic triple
above a sink. Otherwise the scores are $1,1,2,2$. Label each
equal-score pair in the direction of its arc, placing the
lower pair first. Vertex $0$ already has its only win and
vertex $3$ has its only loss. The other scores force $1\to2$.

For $b\in B$ let $h_b$ be the mask of vertices in $O$ beating
$b$. A profile consists of a type and a nondecreasing list of
$t$ masks from $1$ to $15$. This sorting only relabels $B$.
Even repeated masks represent distinct vertices and hence
distinct variables and possible active labels.

\begin{proposition}[Finite calculation]\label{p:finite}
Discard profiles in which a vertex of $O$ has outdegree less
than four, or an arc of $O$ passes the two-step test.
For each remaining profile with $0\le t\le6$ there exists a
head $y\in O$ satisfying the transfer conditions of
Lemma~\ref{l:transfers} simultaneously for all $S\subseteq B$.
Table~\ref{tab:counts} gives the counts. For $t\le5$ every
recorded head maximizes full outdegree among those with at least
two wins in $O$.
\end{proposition}

\begin{table}[t]
\caption{Enumeration by type. The degree column counts profiles
after the first filter. The last column counts pairs consisting
of a retained profile and an active set.}\label{tab:counts}
\centering
\begin{tabular}{crrrrrr}
$t$ & Type & All & Degree & Retained & Maximizer & Pairs\\
\hline
$0$--$2$ & each & $136$ & $0$ & $0$ & $0$ & $0$\\
$3$ & $0$ & $680$ & $5$ & $0$ & $0$ & $0$\\
$3$ & $1$ & $680$ & $0$ & $0$ & $0$ & $0$\\
$4$ & $0$ & $3\,060$ & $184$ & $25$ & $25$ & $400$\\
$4$ & $1$ & $3\,060$ & $93$ & $21$ & $21$ & $336$\\
$5$ & $0$ & $11\,628$ & $2\,170$ & $685$ & $685$ & $21\,920$\\
$5$ & $1$ & $11\,628$ & $1\,487$ & $588$ & $588$ & $18\,816$\\
$6$ & $0$ & $38\,760$ & $13\,609$ & $6\,055$ & $6\,038$ & $387\,520$\\
$6$ & $1$ & $38\,760$ & $10\,706$ & $5\,495$ & $5\,495$ & $351\,680$\\
\hline
\multicolumn{4}{r}{Total retained}&$12\,869$&$12\,852$&$780\,672$
\end{tabular}
\end{table}

\begin{proof}[Verification of Proposition~\ref{p:finite}]
Each line of \file{shell-choices.txt} records
$t$, the type, the $t$ sorted masks and $2^y$. We give the
enumeration and two procedures for checking it. The code and
outputs are included in the source archive.

\smallskip
\noindent\emph{Enumeration.}
There are $\binom{14+t}{t}$ multisets per type. Generate a list
one mask at a time, always starting the next loop at the last
chosen value. The full outdegree of $i\in O$ is its row sum
in~\eqref{e:types}, counting set bits, plus the number of masks
containing $i$. Let $A_i$ be the actual set of vertices beaten by
$i$, contained in $O\cup B$. For $i\to j$ in $O$, the two-step
test is exactly
\[
 A_i\setminus(A_j\cup\{j\})=\varnothing,\qquad
 A_j\setminus A_i\ne\varnothing .
\]
Those two differences list the possible middle vertices. There
is no need to specify any arcs inside $B$.

\smallskip
\noindent\emph{Coefficients.}
The program \file{shell.cpp} extends paths one unused label at a
time. For each sign it starts at the required endpoint and
stops at the other. At vertices of $K$ it follows the given arcs.
At a vertex of $B$ it allows any unused successor. Maintain three
sets along a branch of the recursion.
\begin{itemize}
\item $U$ consists of the visited vertices of $B$.
\item $L$ consists of the tails in $B$ of steps to $K$ that
would be absent in an inactive row.
\item $F$ consists of the ordered steps within $B$.
\end{itemize}
On reaching the target, add the sign to the coefficient indexed
by $F$ in every row $S$ with $L\subseteq S\subseteq U$.
Indeed $L\subseteq S$ permits the necessary extra arcs, and
$S\subseteq U$ enforces all mandatory visits. The only remaining
conditions are the variables in $F$. This counts every permissible
word once at each relevant support, including the one-letter
interior for a triangle and the empty interior for the direct step.

\smallskip
\noindent\emph{Choice and matching.}
First try eligible heads of largest outdegree, where eligibility
means at least two wins in $O$. Next try the other eligible heads,
then the remaining heads, giving precedence there to a tie with
the largest eligible outdegree. Break ties by decreasing label.
Accept a head only if the following test succeeds at every $S$.
After cancellation, assign positive units to proper negative
divisors, trying larger divisors first and using the constant last.
If this greedy attempt fails, start again with an integer flow.
Join the source to each positive $F$ with capacity $c_F$,
each such $F$ to every negative $D\subseteq F$ with capacity
$c_F$, and each negative $D$ to the sink with capacity $-c_D$.
Saturating the source edges gives the required distribution by
flow conservation. A positive constant is an immediate failure.
The routine uses augmenting paths and integer residual capacities.
A failed attempt never certifies a head.

\smallskip
\noindent\emph{Independent check.}
The program \file{shell-check.cpp} first generates all $64$
labelled tournaments on four vertices and tries all permutations.
It finds $32$ with a source, $24$ of type zero and $8$ of type one.
It generates mask lists by choosing the positions of $t$ stars
among $t+14$ positions, incrementing the mask at each bar.
It tests the two-step conditions by trying all middle vertices.
It consumes exactly one certificate entry for each surviving
profile, rejecting missing, repeated and extra entries.

For the count, delete $x$ instead. For a fixed support and
input, the positive paths now start in $O$ and end at $y$,
including the singleton $y$. The negative paths start at $y$
and end in $B$, since exactly $B$ has arcs into $x$ in the
contracted graph. Prepending or appending $x$ recovers the two
path sets counted above. The program enumerates these words
from each starting label in $O$. A bit vector records the
supports still permitting all steps. At termination it retains
only supports contained in the visited set. After cancellation
it checks divisibility by a separate assignment procedure.
If a sequential allocation fails, it uses alternating paths
to reassign individual units, then tests every assigned pair,
demand and capacity. This calculation gives the same retained
counts and validates all $780\,672$ comparisons. The $17$
recorded choices outside the maximizer column are all $y=1$
in type zero. These counts describe the certificate. They do
not assert that another choice would fail on a tournament.

\smallskip
\noindent\emph{Arithmetic.}
With endpoints fixed there are at most nine optional internal
labels. In either direction at most
\[
                 \sum_{j=0}^9\frac{9!}{(9-j)!}=986\,410
\]
words can contribute for a support. This bounds the total of
each sign even before cancellation. Thus all individual
coefficients, demands, capacities and flow values fit in signed
$32$-bit integers. Totals over supports use $64$ bits.
A path uses at most five steps within $B$ and their union is
a disjoint collection of directed paths. The number of possible
step sets, counting unused labels as singletons, is at most
$\sum_{k=1}^6 6!\binom{5}{k-1}/k!=4051$. To see this, extend
to six labels by padding, order them, insert $k-1$ cuts and
forget the order of the resulting nonempty lists. Subsets of
a step set satisfy the same bound. The two implementations use
at most $36$ bits for a step set and $64$ bits for the list of
possible supports.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:four}]
The first test gives descent by Lemma~\ref{l:path}, uniformly
in the unspecified data. If it is unavailable then $O$ has no
source. Relabel it by~\eqref{e:types}, order $B$ by masks, and
apply Proposition~\ref{p:finite}. Lemma~\ref{l:transfers} gives
descent at the single recorded head for every completion.
\end{proof}

\section{Checks on actual tournaments}\label{s:actual}

\subsection{A prime completion with six second neighbors}
A module is a set seen uniformly by each outside vertex.
A tournament is prime if no module has size strictly between
one and its order. Take type zero, $x=4$, and masks
\[
                 1,\ 1,\ 1,\ 7,\ 11,\ 14
\]
at labels $5,\ldots,10$. Use $E=\{11,12,13\}$. On $B\cup E$
put $5+i\to5+j$ if $j-i$ modulo nine belongs to $\{1,2,4,6\}$,
with $0\le i,j\le8$. This gives the rows
\[
\begin{gathered}
 994,\ 1796,\ 1289,\ 1539,\ 15,\ 2782,\ 5534,\\
 11038,\ 5688,\ 11348,\ 6321,\ 12639,\ 8895,\ 1407.
\end{gathered}
\]
The entry in \file{shell-choices.txt} selects $4\to1$, although
vertex $1$ has only one win in $O$. The choice works even if all unspecified arcs and
the size of the exterior are changed.

For primeness, \file{shell-controls.py} checks every subset of size
between two and thirteen for uniform exterior incidence. Every arc has
a two-step shortcut. For sets $A$ with at least three vertices
on either shore the minimum number of arcs leaving $A$ is nine.
The minimum number of external out-neighbors over nonempty $A$
that leave at least one other vertex outside $A$ and its
out-neighbors is four. This gives vertex connectivity four.
Indeed deleting the external out-neighbors separates $A$ from
the remaining vertices, and after any separating deletion a
last strong component has all its external out-neighbors among
the deleted vertices.

The program \file{shell-direct.cpp} finds $2\,406\,282$ cycles.
For this calculation, root each cycle at its least label $r$ and extend paths only by
unused labels larger than $r$. Store counts by visited set and
last vertex. Each path whose last vertex beats $r$ contributes
its count once. Repeating from scratch after each of the $91$
reversals gives $48$ decreases. An independent enumeration of
simple paths checks~\eqref{e:path} at every arc. For the four
outgoing arcs the counts are
\[
 \begin{array}{c|rrr}
 y&P(4,y)&P(y,4)&C(T^{4y})\\ \hline
 0&132\,332&496\,731&2\,041\,882\\
 1&290\,944&418\,379&2\,278\,846\\
 2&321\,190&448\,603&2\,278\,868\\
 3&331\,740&438\,726&2\,299\,295
 \end{array}
\]
For a check of the contraction, the program fills each terminal
in turn with no word or with an ordered nonempty subset of the
remaining exterior vertices. Testing the incoming and internal
steps gives $92$ records, of which $76$ distinct pairs $(D_R,S)$
remain after grouping. Counting mandatory paths on these graphs
and summing with multiplicities reproduces both path columns.
For $y=1$ the largest record difference is $-800$.

\subsection{Two prime basin examples}
Two earlier prime examples \cite{Basins} have a distinguished
cyclic triple on $0,1,2$. Each of its three reversals increases
the total by $5\,213$ at order $18$ and by $60\,139\,915$ at
order $27$. We test the local conditions at every minimum
outdegree vertex in both orientations. There are three such
vertices per row, equivalent by rotation of the triples.
Table~\ref{tab:basins} gives one representative in each case.
\begin{table}[t]
\caption{Tests at minimum outdegree in the original and converse
tournaments. The last column gives an actual reversal total.}
\label{tab:basins}
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcrrrrr@{}}
Order & Converse & $\out(x)$ & $t$ & Arc & Original & After\\
\hline
18 & no & 3 & 11 & $15\to1$ & $188\,912\,652$ & $139\,033\,212$\\
18 & yes & 3 & 14 & $3\to0$ & $188\,912\,652$ & $131\,096\,703$\\
27 & no & 4 & 18 & $24\to1$ & $190\,993\,844\,628\,354$ & $150\,731\,476\,313\,681$\\
27 & yes & 4 & 22 & $6\to0$ & $190\,993\,844\,628\,354$ & $146\,851\,027\,174\,297$
\end{tabular}
\end{table}

At order $18$ the source of $O$ supplies the two-step test.
At order $27$ there is neither such a source nor a qualifying
internal arc in $O$. The values of $t$ exceed six, so the new
certificate makes no prediction there. Both displayed choices
at order $27$ maximize full outdegree among eligible heads.
Their signs are obtained from the exact labelled counts.
All four outgoing choices at each of these tails decrease the
total. The example distinguishes failure at a prescribed triangle
from failure of existence.

\section{The remaining case}\label{s:scope}

Here we collect the implications for a possible counterexample.
We specify the earlier inputs separately because the proof of
Theorem~\ref{t:four} does not need their larger enumerations
or asymptotic estimates.

\begin{corollary}\label{c:remaining}
Let $T$ be a smallest counterexample to the tournament question.
Then $T$ is strong, has order $n\ge14$ and has minimum indegree
and outdegree at least four. The following conditions hold
simultaneously.
\begin{enumerate}
\item Each vertex of outdegree four has at least seven vertices
at distance two, and the dual bound holds at indegree four.
\item All nontransitive modules have at least ten vertices.
Every cut with both shores of size at least three has at least
eight arcs in each direction.
\item Deleting at most two vertices leaves a strong tournament.
If deletion of three vertices leaves several strong components,
the first and last have at least eight vertices each. In
particular $T$ is strongly four-connected if $n\le18$.
\end{enumerate}
\end{corollary}

\begin{proof}
The strong components of a tournament are ordered with all
intercomponent arcs pointing forward. An arc reversal inside
one component leaves these arcs unchanged, so its effect on the
total is its effect inside the component. A nontransitive
tournament contains a cyclic component. Minimality therefore
gives strong connectivity. The census through order thirteen
\cite[Theorem 1.1]{Thirteen} gives the order bound.
Proposition~\ref{p:three} at a minimum tail, and in the converse,
gives the two degree bounds. Now apply Corollary~\ref{c:four}.

For the module assertion suppose a nontransitive module of order
at most nine exists. Take a cyclic strong component $H$ of the
module. It is a module of $T$ since the other components are
ordered with respect to $H$. If an arc on a triangle in $H$
has no two-step shortcut in $H$, no outside vertex can give it
a shortcut either. Lemma~\ref{l:path} then gives descent.
In the remaining cases the calculation of \cite{Module} gives
a reversal reducing triangles in $H$, increasing no cycle count
at any other length in $H$ and increasing no count of ordered
disjoint path tuples of a given total size and number of paths.
In a cycle meeting both $H$ and its
exterior, root at the least exterior label and fix the exterior
word and the gaps occupied by nonempty internal paths. The
boundary tests are independent of the internal labels. Thus the
number of completions at a prescribed length is exactly a path-tuple
count whenever the boundary tests pass. Summation gives descent.

The two-deletion result is recalled in \cite[Section 1,
Inputs and counting convention]{Cuts}. For cuts and separating
triples use \cite[Theorem 1.1 and Corollary 1.2]{Cuts}. In particular the last component after a
separating triple has external out-neighbors only among those
three vertices. It must have order at least eight by the
external-neighborhood bound there. Apply the converse to the
first component. Two such components require $n\ge8+3+8$.
\end{proof}

\subsection{What the size and choice bounds leave open}
The order-thirteen calculation extends the earlier two-vertex
extension method at order eleven \cite{Eleven,Thirteen}.
At order thirteen take the converse if necessary so that the
minimum of all indegrees and outdegrees is attained as an
outdegree. Take a tail attaining that minimum. For minima four
and five together there are nine exceptional marked types for
arbitrary eligible choice. Each has a proper
nontrivial module, and every maximizing eligible choice works
\cite[Theorem 1.2]{Thirteen}. The arbitrary eligible choice
already fails on a prime example of order fourteen in that
paper. Theorem~\ref{t:four} instead uses the incidence with $B$,
and allows the ambient order to be arbitrarily large.

There are further restrictions even without a small degree
or separator. Let $b(T)$ be the minimum number of backward
arcs in a linear order. In any sequence of strong counterexamples
of increasing order one must have $b(T)>n/20$ and
$b(T)=o(n^2)$ by \cite[Sections 11--12]{Dense}.
In nondecreasing order of outdegrees, call an arc to a higher
rank a rise. If the longest rise has span $G$, then, for every
fixed $0<\delta<1$ and sufficiently large $G$, the interval
of ranks within $100G$ of its tail must contain more than
$G^{2-\delta}$ rises. This is \cite[Theorem 1.1]{Sparse} with
scale $G$ and relative span one.

The prime case does not justify prescribing an extreme scorer.
There are strong prime tournaments in which every reversal
incident with either unique extreme scorer strictly increases the
total \cite[Theorem 1.1]{Extreme}. Nor does the maximum decrease
in triangles determine the sign for all cycles. Paired prime
examples can have identical labelled scores and the same unique
maximizing arc with opposite signs \cite{Pair}. These examples
obstruct selection rules. Each has decreasing arcs elsewhere.

For a vertex of outdegree four, the present comparison leaves
open the case of at least seven second neighbors after the
two-step test fails. It also gives no general choice when both
minimum degrees exceed four. In particular no reduction here
eliminates all prime tournaments satisfying the conditions
above.

\clearpage
\section{Verification and attribution}

\subsection{Reading the certificate}
In the second case of Theorem~\ref{t:four}, label $O$ as
in~\eqref{e:types}.
Compute each column by adding $2^i$ for every $i$ beating its
terminal, then sort the columns. After the degree and two-step
tests, there is one line in the file with the resulting prefix.
Read the last field as a one-bit mask and undo the labelling
of $O$. For example, the entries
\[
\begin{array}{cc|rrrrrr|c}
 t & \text{type} & \multicolumn{6}{c|}{\text{columns}} & 2^y\\ \hline
 4 & 0 & 1&7&10&15&&&8\\
 6 & 0 & 1&1&1&7&11&14&2
\end{array}
\]
select $y=3$ and $y=1$ respectively. The second line applies to the
prime completion of Section~\ref{s:actual}. For repeated column
values, any ordering of the equal labels works since the test
allows every assignment to the variables.

\subsection{Reproduction}
Run \file{sh shell-replay.sh} in the ancillary directory to
regenerate the head table, check it independently and repeat
the finite controls. The checker reports both signs' coefficient
magnitudes after cancellation at each profile and support,
summed by type and size. It requires every transfer test to
succeed separately.

A deliberately incorrect head illustrates
the distinction between an actual reversal and the relaxed
polynomial test. In type zero take the columns $(1,7,10,15)$,
activate the last three terminals and set all twelve Boolean
variables to one. For $y=1$ the forward and return counts are
$828$ and $810$. This violates the sufficient inequality.
The recorded $y=3$ gives $898$ and $968$ on that input and
passes every support. Both orientations within $B$ are allowed
in this test. The program \file{shell-audit.py} checks all
$16\cdot 2^{12}$ inputs per head. It finds five violations for
$y=1$ and none for $y=3$. It also recounts cycles at order
fourteen by dividing each rooted count by its length, and checks
the basin totals by assigning disjoint paths to the gaps between
the visited members of the distinguished triple.

The Lean file \file{Shell.lean} proves the monomial comparison,
the transfer inequality for any finite flow satisfying the
displayed conditions and the deduction of a single decreasing
reversal from such transfers and an explicit path decomposition.
It uses the cycle and path definitions and path identity in
\file{PathBridge.lean}, adapted from the public formalization
\cite{Formal}. The contraction argument, finite enumeration and
program implementations have not been formalized in Lean.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem and the prime case,
specified the cycle convention and directed the verification
against the two basin examples. OpenAI Codex developed the
arguments, implementations and formal checks and drafted the
manuscript. Separate computational checks and independent
readings by Codex are internal verification. The manuscript
is an unrefereed preprint.

\end{document}